\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[width=147mm,height=232mm,centering,headsep=6mm]{geometry}
\usepackage{needspace}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfsubject={Very ampleness on threefolds with numerically trivial canonical class}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\mm}{\mathfrak m}
\newcommand{\bfr}{\mathfrak b}
\newcommand{\pa}{p_a}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\wt}{wt}
\newcommand{\papersection}[1]{\section{#1}%
  \markboth{\MakeUppercase{#1}}{\MakeUppercase{Fujita's conjecture for Calabi--Yau threefolds}}}

\title{Fujita's conjecture for Calabi--Yau threefolds}
\author{David Fernandez-Caballero}
\date{29 December 2026}

\begin{document}
\begingroup\small\setbox0=\hbox{\(x\)}\endgroup
\begin{abstract}
Let \(L\) be an ample line bundle on a smooth complex projective
threefold \(X\) with numerically trivial canonical class \(K_X\equiv0\). We prove that \(K_X+mL\) is very
ample for \(m\ge5\). If \(L^3\ge2\), the same holds for every line
bundle numerically equivalent to \(mL\). The proof uses a general
member of \(|L|\), which is a Gorenstein stable surface. When
\(L^3=1\) we prove that \(K_X\sim0\) and that the section ring of
\(L\) is generated in degrees at most five.
\end{abstract}
\maketitle

\papersection{Introduction}

Fujita conjectured that if \(L\) is an ample line bundle on a smooth
projective variety \(X\) of dimension \(n\), then \(K_X+mL\) is
globally generated for \(m\ge n+1\) and very ample for \(m\ge n+2\)
\cite[Problem~1]{Fujita88}. In dimension three the freeness assertion
is a theorem of Ein and Lazarsfeld \cite{EL}. We prove the very
ampleness assertion for threefolds with numerically trivial canonical
class \(K_X\equiv0\).

\begin{theorem}\label{main}
Let \(X\) be a smooth projective threefold over \(\CC\) with
\(K_X\equiv0\), and let \(L\) be an ample line bundle on \(X\).
Then \(K_X+mL\) is very ample for every integer \(m\ge5\).

If \(L^3\ge2\), every line bundle numerically equivalent to \(mL\)
is very ample for every integer \(m\ge5\).
\end{theorem}

In particular, on a Calabi--Yau threefold \(mL\) is very ample for
every \(m\ge5\). Here we use Calabi--Yau to mean that \(K_X\sim0\),
without any condition on \(H^1(X,\OO_X)\).

The bound is sharp. Consider Oguiso's example
\cite[p.~1]{Oguiso}, a general hypersurface
\[
             X=X_{10}\subset\PP(1,1,1,2,5),\qquad L=\OO_X(1).
\]
The monomials of degree ten have no common zero. In particular
the fifth and second powers of the last two coordinates allow \(X\)
to avoid both singular points of the ambient space. Thus \(X\)
is smooth by Bertini and \(L\) is an ample line bundle. We have
\(L^3=10/(2\cdot5)=1\) and \(K_X\sim0\) by adjunction.
The hypersurface ring is Cohen--Macaulay, so it is the full
section ring of \(L\).
The equation is quadratic in the coordinate of weight five.
Projection away from this coordinate gives a finite morphism of
generic degree two to \(\PP(1,1,1,2)\). No section of \(4L\)
distinguishes the two points of a general fibre.
In fact, for \(K_X\sim0\) and \(H^1(X,\OO_X)=0\), Liu
\cite[Theorem~2]{Liu} shows that failure of birationality at four
requires \(L^3=1\) or \(h^0(X,L)=1\).

In the numerical setting of Theorem~\ref{main}, Jiang
\cite[Theorems~1.7 and~3.2]{Jiang} proved that every line bundle
numerically equivalent to \(mL\) gives a birational map for
\(m\ge5\).
Ghidelli and Lacini \cite[Theorem~5.2 and Table~1]{GL} proved that
\(K_X+mL\) separates any two distinct points on every smooth
projective threefold for \(m\ge5\). The remaining issue is the
separation of tangent directions.
Lee \cite[Theorem~1.2]{Lee} gives very ampleness of \(mL\) for \(m\ge9\).
For \(K_X\sim0\) and \(H^1(X,\OO_X)=0\), Gallego and Purnaprajna
\cite[Corollary~1.10]{GP} proved that \(mL\) gives a projectively
normal embedding for \(m=8\) and all \(m\ge10\) when \(L^3=1\),
and for \(m=6\) and all \(m\ge8\) when \(L^3>1\).
Bayer, Bertram, Macrì and Toda
\cite[Proposition~4.2 and Remark~4.3]{BBMT} showed that the very
ampleness of \(K_X+5L\) in our setting follows from a conjectural
inequality in tilt stability. Bayer, Macrì and Stellari
\cite[Corollary~1.5]{BMS} obtained the bound five in this way
for Calabi--Yau threefolds of abelian type.

\Needspace{6\baselineskip}
\subsection*{The argument}
Fix a general section \(s\) of \(L\) and put \(S=(s=0)\).
There is always such a section, though it may be unique up to a
scalar. A slight extension of Kawamata's argument
\cite[Proposition~4.2]{Kaw00} shows that \(S\) is a Gorenstein
stable surface. Adjunction gives
\[
                  K_S=(K_X+L)|_S\equiv L|_S.
\]
In particular \((K_X+mL)|_S\) differs from \(mK_S\) by
\(-(m-1)K_X|_S\). Thus the question of numerical twists arises
on the surface even for the first assertion of the theorem.
Theorem~\ref{stable} gives the required embedding of \(S\).
Its proof adapts the method of Liu and Rollenske
\cite[\S4.B]{LR26}. The surface may be reducible, and a tangent
direction on its double curve need not come from either branch.
Once the surface is embedded, multiplication by \(s\) accounts
for the remaining directions along \(S\).

On the affine open set \(X\setminus S\), division by powers of
\(s\) turns sections of \(jL\) into functions with poles of order
at most \(j\) along \(S\). When \(L^3\ge2\) it will suffice to
study these functions on a single curve. Indeed, \(3L\) and all
its numerical twists are then globally generated. If a length-two
scheme in this open set is not separated by \(M\equiv mL\), it
must already be contracted by \(|M-(m-3)L|\). A general member
of this system through the scheme is a normal surface. It may be
singular at the very point where we want to separate a tangent
vector. We use the weights \(1,2,2\), giving weight one to a
parameter along the vector, to put it in a complete intersection
of length at most three on the surface.

Langer's theorem now gives an integral curve \(D\) of \(L\)-degree
one on which the \emph{complete} system of \(M|_D\) fails to
separate the scheme. But \(s\) has just one simple zero on \(D\).
Dividing suitable sections of \(3L,4L,5L\) by the corresponding
powers of \(s\) gives functions with poles of orders \(3,4,5\) at
this point and no other poles. There are at most two gaps, so
\(\pa(D)\le2\). Every line bundle of degree at least five on
such a curve is very ample.

When \(L^3=1\), even \(3L\) can have base points. In this case
we prove that \(K_X\sim0\) and that functions with poles of order
at most five along \(S\) generate the whole coordinate ring of
\(X\setminus S\). In fact restriction to \(S\) identifies the
section ring modulo \(s\) with the canonical ring of \(S\),
\[
                        R(X,L)/(s)=R(S,K_S).
\]
It suffices to generate the canonical ring of \(S\) in degrees at
most five. Here \(K_S^2=1\), and the case \(h^0(X,L)=1\) is
precisely that of a numerical Godeaux surface. We show that its
bicanonical pencil has no fixed curve, even on a nonnormal surface.
The generation problem then reduces to two restriction maps, in
degrees three and four, to the base scheme of length four.
The argument in volume one depends on having the actual powers of
\(L\) and gives no conclusion about arbitrary numerical twists at
five.

\medskip
\noindent\textbf{Use of AI:} The proof and the text of this
manuscript were generated primarily by GPT-6.2 and GPT-6.3 Astra,
under the author's direction.

\papersection{The stable surface section}\label{reduction}

We work over \(\CC\) and write line bundles additively. A line
bundle separates a finite subscheme if restriction of its global
sections to that subscheme is surjective. Very ampleness on a
projective scheme can be tested on subschemes of lengths one and
two. We refer to a scheme of length two supported at \(x\) as a
tangent vector at \(x\). It specifies a line in the Zariski tangent
space. Separating this scheme prescribes a value and a derivative
in the given direction. Once a nonvanishing section is available,
separation in every direction is equivalent by linear algebra to
surjectivity on first jets.

\enlargethispage{\baselineskip}
Let \(X,L\) be as in Theorem~\ref{main}.
We shall use the following form of vanishing several times. If
\((Y,\Delta)\) is a projective semi-log-canonical pair and \(A\)
is Cartier with \(A-(K_Y+\Delta)\) ample, then for any reduced
union \(W\) of strata,
\begin{equation}\label{strata}
    H^i(Y,A)=H^i(Y,\II_W\otimes\OO_Y(A))=0\qquad (i>0).
\end{equation}
This is Fujino's vanishing theorem
\cite[Theorems~1.10 and~1.11]{Fujino}. In particular, sections
on \(W\) lift to \(Y\).

\begin{proposition}\label{section}
The system \(|L|\) is nonempty. Its general member \(S\) is a
connected Gorenstein stable surface with
\[
  K_S=(K_X+L)|_S\equiv L|_S,\qquad K_S^2=L^3,\qquad
  \chi(\OO_S)=h^0(X,L).
\]
\end{proposition}

\begin{proof}
Nonvanishing follows from Kawamata \cite[Proposition~4.1]{Kaw00},
since \(K_X\) is nef and \(L-K_X\) is ample. For \(K_X\sim0\)
the assertion on singularities is \cite[Proposition~4.2]{Kaw00}.
We give the argument for \(K_X\equiv0\).

Suppose that the log canonical threshold \(c\) of a general
\(S\in |L|\) is less than one. Off the base locus \(S\) is smooth
by Bertini, so a minimal log canonical centre \(V\) of \((X,cS)\)
is contained in the base locus. By subadjunction
\cite[Theorem~1.2]{FG}, \(V\) is normal and carries an effective
\(\QQ\)-divisor \(\Delta_V\) such that \((V,\Delta_V)\) is klt and
\[
       K_V+\Delta_V\sim_{\QQ}(K_X+cS)|_V.
\]
Thus \(L|_V-(K_V+\Delta_V)\equiv(1-c)L|_V\) is ample. Since
\(\dim V\le2\), effective nonvanishing
\cite[Theorem~3.1]{Kaw00} gives \(H^0(V,L|_V)\ne0\).
But \(L-(K_X+cS)\) is ample on \(X\) as well. By \eqref{strata}
every such section lifts to \(X\), a contradiction.

Consequently \((X,S)\) is log canonical. The Cartier divisor \(S\)
is reduced and Gorenstein.
By adjunction \cite[11.16(1) and 11.17(2)]{Kollar}, \(S\) is nodal
in codimension one and its normalization with the different is log
canonical. The different is precisely the reduced conductor, having
coefficient one on each branch at a codimension-one node. Thus
\(S\) is semi-log-canonical.
Its canonical bundle \((K_X+L)|_S\) is ample with square \(L^3\).
Moreover \(H^1(X,-L)=0\) by duality and Kodaira vanishing, so
\(S\) is connected.

\enlargethispage{1.3\baselineskip}
Finally Riemann--Roch and \(K_X\equiv0\) give
\(\chi(\OO_X)=0\) and \(\chi(K_X+L)=\chi(L)\). The divisor
sequence and duality now give
\[
 \chi(\OO_S)=-\chi(-L)=\chi(K_X+L)=h^0(X,L).\qedhere
\]
\end{proof}

Fix \(S=(s=0)\) as above. If \(A\equiv kL\), Kawamata's
criterion \cite[Theorem~3.1]{Kaw97} gives
\begin{equation}\label{free}
  A\ \text{is globally generated for }\ k\ge4,\
  \text{ and also for }\ k=3\ \text{if }\ L^3\ge2.
\end{equation}
Indeed, for \(H=A-K_X\) and any integral curve \(C\) and surface
\(F\) in \(X\),
\[
        H\cdot C\ge k\ge3,\qquad H^2\cdot F\ge k^2\ge9,
        \qquad H^3=k^3L^3>27.
\]

If \(L^3\ge2\), it follows that \(3K_S\) is globally generated,
by restriction of \(3(K_X+L)\). If \(L^3=1\), Riemann--Roch on
the stable surface \cite[Corollary~3.2]{LR16} gives
\[
                 h^0(S,2K_S)=\chi(\OO_S)+1\ge2.
\]
In either case, for \(M\equiv mL\) with \(m\ge5\), the bundle
\(M|_S\equiv mK_S\) is very ample by Theorem~\ref{stable} below.
All its sections lift since \(H^1(X,M-L)=0\). Both \(M\) and
\(M-L\) are globally generated by \eqref{free}. If just one of
two points lies on \(S\), multiply \(s\) by a section of \(M-L\)
nonzero at the other. On a tangent vector supported on \(S\) but
not contained in it, \(s\) is a nonzero multiple of the nilpotent
generator of the dual numbers. This time we multiply by a section
of \(M-L\) nonzero at the support. Thus only schemes of length
two in \(X\setminus S\) remain.

\papersection{Very ampleness on stable surfaces}\label{surfsect}

By a Gorenstein stable surface we mean a projective surface with
semi-log-canonical singularities and ample Cartier canonical divisor.
We allow reducible surfaces.

\begin{theorem}\label{stable}
Let \(S\) be a connected Gorenstein stable surface, \(K=K_S\),
and let \(B\) be a line bundle numerically equivalent to \(mK\),
where \(m\ge5\). Then \(B\) is very ample if either of the following
holds.
\begin{enumerate}
\item[\rm(i)] One of \(2K,3K\) is globally generated.
\item[\rm(ii)] \(K^2=1\) and \(h^0(S,2K)\ge2\).
\end{enumerate}
\end{theorem}

For \(B=mK\), Liu and Rollenske's preprint
\cite[Theorem~1.1]{LR26} gives very ampleness for all Gorenstein
stable surfaces, as part of a more general theorem on stable log
surfaces. We adapt their proof in \cite[\S4.B]{LR26}, without
using their freeness or very ampleness results.
Following their Proposition~4.4 and Lemmas~4.5 and~4.6, we first
separate on the double curve and then use adjoint sections on the
normalization. The calculation of first jets at a pinch point
follows their proof of Proposition~4.4. This leaves the tangent
vectors at zero-dimensional semi-log-canonical centres. For these
we cut by a bicanonical or tricanonical curve through the vector,
as in \cite[Lemmas~4.8, 4.9 and~4.11]{LR26}. For a reduced
tricanonical curve we use the parity of the intersection length
in \eqref{intersection}. For doubled bicanonical curves, the
conductor estimate \eqref{conductor} and the pairing \eqref{double}
give the required genus bound without assumptions on the geometric
genus of the surface or on the position of the support in the
base locus.

\subsection*{Two criteria for separation}
For a Cohen--Macaulay projective curve \(C\), a line bundle \(A\)
is very ample if
\begin{equation}\label{curve}
             \deg A|_F\ge2\pa(F)+1
             \quad\text{for every nonempty subcurve }F\subseteq C.
\end{equation}
This is the criterion of Catanese, Franciosi, Hulek and Reid
\cite[Theorem~1.1]{CFHR}. Here a subcurve is a pure one-dimensional
closed subscheme, possibly \(C\) itself, and
\(\pa(F)=1-\chi(\OO_F)\). The criterion applies also to nonreduced
curves.

When \(C\) is reduced and Gorenstein and \(C=F\cup E\) with no
common components, we shall use the formula
\begin{equation}\label{intersection}
       \deg\omega_C|_F=2\pa(F)-2+\ell(F\cap E).
\end{equation}
Indeed, restriction to \(F\) maps the ideal of \(E\) in \(C\)
isomorphically to
\(\II_{F\cap E,F}\). It is the annihilator of the ideal of \(F\),
so finite duality gives
\(\omega_F=\II_{F\cap E,F}\otimes\omega_C|_F\).
Taking Euler characteristics proves \eqref{intersection}.

On normal surfaces we use the following consequence of Langer's theorem.

\begin{lemma}\label{langer}
Let \(T\) be a normal projective Gorenstein surface and \(N\) a
nef Cartier divisor. Suppose that \(K_T+N\) fails to separate a
scheme \(Z\) of length one or two, but separates every proper
subscheme of \(Z\). Assume that
\begin{enumerate}
\item[\rm(i)] \(N^2\ge16\) and either \(Z\) is reduced or its support
is a smooth or Du Val point~of~\(T\),~or
\item[\rm(ii)] \(N^2\ge24\) and \(Z\) is contained in a
zero-dimensional local complete intersection in \(T\) of length
at most three.
\end{enumerate}
There is an effective Weil divisor \(D\) on \(T\), containing \(Z\),
with \(N\cdot D<4\), such that
\[
  H^0(D,(K_T+N)|_D)\longrightarrow H^0(Z,(K_T+N)|_Z)
\]
is not surjective.
\end{lemma}

\begin{proof}
Write \(\delta_Z\) for Langer's invariant of a Gorenstein cluster
\cite[Definition~1.1.2 and \S1.1.3]{Langer}. It is additive over
the support. A reduced point contributes at most four, and at a
smooth or Du Val point the contribution is at most four times the
length \cite[(0.3.2)--(0.3.3)]{Langer}. Thus \(\delta_Z\le8\)
in (i). In (ii) we have \(\delta_Z\le12\), by monotonicity under
inclusion of Gorenstein clusters and the formula
\(\delta_\xi=4\ell(\xi)\) for a local complete intersection
\(\xi\) in a Gorenstein surface
\cite[p.~47 and Corollary~2.8]{Langer}.

Since \(Z\) has length at most two, it is Gorenstein. In either
case \(N^2>\delta_Z\), and the nefness of \(N\) means that its
Zariski decomposition has zero negative part. Thus
\cite[Theorem~0.1(1) and~(3)]{Langer} gives failure of separation
by the complete system on a curve \(D\) with divisorial ideal
\(\OO_T(-D)\) and the estimate
\[
   N\cdot D\le
   \frac{\delta_Z}{2(1+\sqrt{1-\delta_Z/N^2})}
   \le\frac{12}{2+\sqrt 2}<4. \qedhere
\]
\end{proof}

\subsection*{The double curve}
We begin the proof of Theorem~\ref{stable}. Let
\(\nu:\bar S\to S\) be the normalization, with conductor curves
\(\bar D\subset\bar S\) and \(D\subset S\). Denote by \(\Sigma\)
the finite set of zero-dimensional semi-log-canonical centres and
give \(W=D\cup\Sigma\) its reduced structure. The pair
\((\bar S,\bar D)\) is log canonical with
\(K_{\bar S}+\bar D=\nu^*K\), and the components of \(D\) are
semi-log-canonical centres. In particular \eqref{strata} gives
\[
                        H^0(S,B)\twoheadrightarrow H^0(W,B|_W).
\]

Recall the geometry away from \(\Sigma\)
\cite[Remark~2.9]{LR16}. The normalization is smooth along
\(\bar D\), which is itself smooth there, and has at worst Du Val
singularities elsewhere over this open set. Indeed, on a minimal
resolution over a point outside \(\Sigma\) the discrepancies of
the pair are integers greater than \(-1\). The canonical divisor
of the resolution and the strict transform of the boundary both
meet every exceptional curve nonnegatively. The effective discrepancy
divisor is thus exceptional and relatively nef, hence zero. It
follows that the exceptional curves are \((-2)\)-curves disjoint
from the strict transform of the boundary. A singularity of the
boundary on the smooth locus would give a point centre upon blowing
up.

The gluing involution on the normalized conductor now gives either
a double crossing or a pinch point
\cite[Theorem~2 and Notation~3]{LR14}. In the former case two
smooth branches are identified along a smooth curve. In the latter
we may take parameters \(y,t\) upstairs with conductor \(y=0\) and
involution \(t\mapsto-t\) on it. A power series descends precisely
when its restriction to \(y=0\) is even in \(t\). Thus the completed
local ring is
\begin{equation}\label{pinch}
     \CC[[y,t^2,yt]]
       =\CC[[x,y,z]]/(x^2-y^2z),\qquad x=yt,\quad z=t^2.
\end{equation}
In particular \(D\) is smooth away from \(\Sigma\).

For every subcurve \(F\) of \(D\) one has
\begin{equation}\label{conductor}
                         \pa(F)\le 2K\cdot F
\end{equation}
as in the proof of \cite[Proposition~31(i)]{LR14}. Indeed, \(F\)
is a reduced union of components, so \eqref{strata} applied to
\(2K\) and \(\II_F(2K)\) gives \(H^1(F,2K|_F)=0\). If \(F\)
meets \(\Sigma\), we have a section of \(2K\) nonzero at such a
point, again by \eqref{strata}. Hence
\[
              1\le\chi(F,2K|_F)=2K\cdot F+1-\pa(F).
\]
Otherwise \(F\) and the part \(\bar F\) of the conductor over it
are smooth. Adjunction and Hurwitz for the double cover
\(\bar F\to F\) give
\[
                2K\cdot F=\deg\omega_{\bar F}\ge4\pa(F)-4,
\]
which suffices for \(\pa(F)\ge2\), the other cases being immediate.
These computations allow disconnected \(F\). Now
\(B\cdot F\ge4K\cdot F+1\), so \eqref{curve} embeds \(D\).
The remaining points of \(W\) are isolated in \(W\), and \(B|_W\)
is very ample.

\subsection*{Sections vanishing on the double curve}
Resolve \(\bar S\) over \(\Sigma\), leaving the other Du Val
points untouched. Write
\[
       Y\xrightarrow{\,g\,}\bar S\xrightarrow{\,\nu\,} S,
       \qquad f=\nu g,\qquad N=f^*(B-K).
\]
The components of \(Y\) are disjoint normal Gorenstein surfaces.
On each of them \(N\equiv(m-1)f^*K\) is nef with \(N^2\ge16\),
since the pullback of \(K\) has positive integral square on every
component. Every curve meeting \(Y\setminus f^{-1}\Sigma\) has
\(N\)-degree at least four, since \(f\) is finite there.
Lemma~\ref{langer}(i) shows that \(K_Y+N\) separates every scheme
of length at most two in this open set. Indeed, a minimal failure
would give a curve of degree less than four with at least one
component meeting the open set. Schemes on different components of
\(Y\) can be treated independently.

We claim that these sections descend to sections of \(B\) vanishing
on \(W\). The inclusion \(g_*\omega_Y\subseteq\omega_{\bar S}\)
holds by reflexivity of the latter sheaf. By finite duality,
\[
   \nu_*\omega_{\bar S}
      =\mathcal{H}\!om_S(\nu_*\OO_{\bar S},\omega_S)
      =\II_D\otimes\omega_S,
\]
where the second equality is the conductor identity
\cite[proof of Proposition~2.5]{LR16}. At a point of
\(\Sigma\setminus D\) the surface is normal and log canonical
but not canonical. A local generator of \(\omega_S\) has a pole
on the resolution, so a regular form upstairs cannot give a
generator there. Twisting by \(B-K\) therefore gives
\begin{equation}\label{descent}
              f_*\OO_Y(K_Y+N)\ \subseteq\ \II_W\otimes\OO_S(B).
\end{equation}

Off \(W\) the inclusion is an isomorphism. This proves separation
there, and a section from \eqref{descent} nonzero at a prescribed
point off \(W\) separates it from any point of \(W\).
Along \(D\setminus\Sigma\) we already control the restriction to
\(D\). It remains to obtain the linear terms in the ideal of \(D\).
In a local trivialization of \(B\), the sections in \eqref{descent}
are obtained upstairs by multiplying by a local equation of
\(\bar D\). At a double crossing \(xy=0\), the coefficients of
\(x\) and \(y\) can thus be assigned independently by prescribing
values at the two preimages.

At a pinch point \(p\) there is only one preimage. The second
coefficient comes from a derivative along \(\bar D\), since
\(yt\), quadratic upstairs, is the linear term \(x\) downstairs.
Indeed, in the coordinates of \eqref{pinch} the descended section
has the form
\[
        y\,a(y,t)\equiv a(0,0)y+
            \frac{\partial a}{\partial t}(0,0)x
            \pmod{\mm_{S,p}^2}.
\]
Thus we need \(a\bmod (y,t^2)\) upstairs. This is precisely
restriction to a tangent vector along the conductor, which is
separated by \(K_Y+N\). Together with the lifts from \(W\)
we obtain all first jets at every point of \(D\setminus\Sigma\).

\subsection*{Tangent vectors at point centres}
Fix \(p\in\Sigma\) and a tangent vector \(Z\) at \(p\).
Take \(j=2\) or \(3\) as in (i), and \(j=2\) in (ii). Since
\(B-(j+1)K\) is ample, \eqref{strata} gives
\[
     H^1(S,B-jK)=0,\qquad
     H^0(S,B-jK)\twoheadrightarrow (B-jK)|_p.
\]
If \(jK\) separates \(Z\), we multiply by a section of \(B-jK\)
nonzero at \(p\). Otherwise we shall find a Cartier curve
\(C\in|jK|\) through \(Z\) on which \(B|_C\) is very ample.
The vanishing above then lifts all the required sections.

In case (i) we can take \(C\) reduced. Indeed, the morphism defined
by \(|jK|\) is finite since \(jK\) is ample. Its restriction to
\(Z\) is constant scheme-theoretically, since in a chart given by
a nonvanishing section all the section ratios on \(Z\) are
constant. Thus the subsystem through \(Z\) has finite base locus,
the fibre over the image point. A general member is Cartier and
contains no curve in the singular locus of \(S\). By Bertini it
is generically reduced, hence reduced by purity.

In case (ii) the surface is integral, since each component
contributes a positive integer to \(K^2=1\). The restriction
map \(H^0(S,2K)\to H^0(Z,2K|_Z)\) has rank at most one.
As \(h^0(2K)\ge2\), there is a member \(C\) through \(Z\),
possibly nonreduced.

In both cases \(C\) is Gorenstein with \(\omega_C=(j+1)K|_C\).
It is connected since \(H^1(S,-jK)=0\) by duality and
\eqref{strata}. On \(C\) itself we have
\[
      B\cdot C-(2\pa(C)-2)=(m-j-1)jK^2\ge3.
\]
If \(C\) is reduced and \(F\) is a proper subcurve with complement
\(E\), formula \eqref{intersection} gives
\[
   B\cdot F-(2\pa(F)-2)
           =\ell(F\cap E)+(m-j-1)K\cdot F.
\]
For \(j=2\) the last term is at least two and the length is positive.
For \(j=3\) the last term may be one, but then the length is even,
since \(\omega_C=4K|_C\). In either case \eqref{curve} applies.

It remains to consider a nonreduced bicanonical curve when \(K^2=1\).
Since \(K\cdot C=2\), its cycle is \(2[F]\) for an integral curve
\(F\) of \(K\)-degree one. This is the only proper subcurve of
\(C\), since a proper subscheme with the same cycle as \(C\)
would give a nonzero ideal of finite length in \(\OO_C\).
It suffices to show \(\pa(F)\le2\). This follows from
\eqref{conductor} if \(F\subset D\).

Otherwise \(S\) is regular at the generic point of \(F\).
Put \(I=\II_{F,S}\) and \(J=\II_{F,C}\). Generically \(J^2=0\),
hence \(J^2=0\) everywhere by purity. Also \(\Ann_{\OO_C}J=J\),
since the quotient by \(J\) of this annihilator is a finite-length
subsheaf of \(\OO_F\). Duality on \(C\) gives
\[
                         J=\omega_F(-3K).
\]
Although multiplication on \(J\) is zero in \(\OO_C\), we can
multiply lifts in \(I\) on the surface. Indeed,
\(I^2\subseteq\OO_S(-C)\), and reducing products modulo
\(I\OO_S(-C)\) gives a pairing
\(J\otimes_{\OO_F}J\to\OO_F(-C)\). In the discrete valuation
ring at the generic point of \(F\) the product of two uniformizers
is an equation of \(C\) up to a unit. Thus we obtain a generically
nonzero map
\begin{equation}\label{double}
              \omega_F\otimes\omega_F\longrightarrow\OO_F(4K).
\end{equation}
If \(\pa(F)\ge3\), inserting a nonzero canonical section in one
factor gives an injection \(\omega_F\hookrightarrow\OO_F(4K)\),
since \(\omega_F\) is torsion-free of rank one. Its degree
\(2\pa(F)-2\) is at least four, so the injection must be an
isomorphism. Now \(\omega_F\) is invertible of degree four and
\eqref{double} would map a line bundle of degree eight nontrivially
to one of degree four. This contradiction proves the required
bound and completes the proof of Theorem~\ref{stable}.
\hfill\(\square\)

\papersection{A second surface section}\label{large}

Suppose \(L^3\ge2\), and let \(M\equiv mL\), \(m\ge5\).
By \S\ref{reduction} and Theorem~\ref{stable}, if \(M\) fails to
separate a scheme \(Z\) of length two, then \(Z\) is disjoint from
\(S=(s=0)\). Put
\[
                        P=M-(m-3)L\equiv3L.
\]
By \eqref{free}, \(P\) is globally generated. Multiplication by
\(s^{m-3}\) maps \(H^0(X,P)\) into \(H^0(X,M)\) and identifies
\(P|_Z\) with \(M|_Z\). Thus the evaluation of \(H^0(X,P)\)
on \(Z\) has rank exactly one.

As in the proof of Theorem~\ref{stable}, the system
\(|\II_Z(P)|\) has finite base locus. A general member \(T\)
of this system is Gorenstein, being a Cartier divisor in \(X\).
It is smooth off the finite base locus, hence normal by Serre's criterion.
It is connected by \(H^1(X,-P)=0\), so it is integral.
Since \(M-P=(m-3)L\), Kodaira vanishing gives a
surjection
\[
                         H^0(X,M)\twoheadrightarrow H^0(T,M|_T).
\]
In particular \(M|_T\) fails to separate \(Z\), and this failure is
minimal since \(M\) is globally generated. By adjunction
\begin{equation}\label{cut}
  M|_T=K_T+N,\qquad
  N=((m-3)L-K_X)|_T,\qquad N^2=3(m-3)^2L^3\ge24 .
\end{equation}

For two distinct points Lemma~\ref{langer} applies immediately.
For a tangent vector it remains to control the singularity of \(T\)
at the support of \(Z\). We adapt the idea of using a multiplier
ideal when the members of a subsystem are singular at a prescribed
point, as in Lee's argument \cite[\S5]{Lee}. Here it is the order
of contact in the given direction that matters.

\begin{lemma}\label{weight}
Suppose that \(M\) fails to separate \(Z\) and that \(Z\) is
supported at one point. Then \(Z\) is contained in a complete
intersection of length at most three in the germ of a general
\(T\in|\II_Z(P)|\) at that point.
\end{lemma}

\begin{proof}
Choose regular parameters \(t,u,w\) at the support \(x\) so that
\(\II_{Z,x}=(t^2,u,w)\). Give \(t,u,w\) weights \(1,2,2\),
respectively. Let \(\bfr\) be the base ideal of \(|\II_Z(P)|\) on
\(X\) and put \(q=\wt(\bfr_x)\), the least weight of its elements.
Thus \(q\ge2\). A general member has an equation of weight \(q\).

Consider the smooth curve germ
\[
                      u=\alpha t^2,\qquad w=\beta t^2.
\]
It contains \(Z\), and for general constants \(\alpha,\beta\)
it meets \(T\) at \(x\) with multiplicity exactly \(q\). Indeed
distinct monomials of weight \(q\) give distinct monomials in
\(\alpha,\beta\) in the coefficient of \(t^q\).
The two equations form a system of parameters in the Cohen--Macaulay
local ring of \(T\), so they cut out a complete intersection of
length \(q\).

Suppose \(q\ge4\). The weight valuation has log discrepancy five
over \(X\), as the Jacobian on the chart \(u=t^2u'\), \(w=t^2w'\)
is \(t^4\). Thus every germ \(a\) in the multiplier ideal
\(\mathcal J=\mathcal J(X,\bfr^{3/2})\) at \(x\) satisfies
\[
                        \wt(a)+5>\tfrac32 q\ge6 .
\]
The germs of weight at least two form precisely the ideal of \(Z\).
Hence \(\mathcal J_x\subseteq\II_{Z,x}\). The coefficient \(3/2\)
still leaves the class
\(M-K_X-\tfrac32 P\equiv(m-\tfrac92)L\) ample.

On a log resolution \(\pi:Y\to X\) with
\(\bfr\OO_Y=\OO_Y(-G)\), the divisor
\[
  \pi^*(M-K_X)-\tfrac32G
       =\pi^*(M-K_X-\tfrac32 P)+\tfrac32(\pi^*P-G)
\]
is nef and big, since the moving system is free. Its fractional
part has simple normal crossings support. Kawamata--Viehweg
vanishing \cite[Theorem~1-2-3]{KMM} after rounding up gives
\[
 H^1\bigl(Y,\OO_Y(\pi^*M+K_{Y/X}-\lfloor\tfrac32G\rfloor)\bigr)=0 .
\]
By the definition of \(\mathcal J\) and the Leray spectral
sequence this implies \(H^1(X,\mathcal J\otimes\OO_X(M))=\nobreak 0\).
The scheme defined by \(\mathcal J\) is finite, since the base
locus is finite, and contains \(Z\). Hence \(M\) separates \(Z\),
a contradiction.
\end{proof}

We may now apply Lemma~\ref{langer} to \eqref{cut} in both cases.
It gives a curve \(D\) through \(Z\) on which the complete system
of \(M|_D\) fails to separate \(Z\), with
\[
                    (m-3)L\cdot D=N\cdot D<4.
\]
Since \(m-3\ge2\), this forces \(L\cdot D=1\). Thus \(D\) is
a prime divisor with its reduced structure. As \(Z\) is disjoint
from \(S\), the section \(s|_D\) is nonzero and cuts out a
single point \(p\) of length one. This is a
smooth point of \(D\), for its maximal ideal is principal.

We return to the untwisted systems on \(X\). For \(j=3,4,5\)
choose \(s_j\in H^0(X,jL)\) nonzero at \(p\), using \eqref{free}.
The functions
\[
               \frac{s_3}{s^3},\quad\frac{s_4}{s^4},\quad
               \frac{s_5}{s^5}
\]
on \(D\) have their only poles at \(p\), of the indicated orders.
By taking products we get every pole order \(n\ge3\). Consequently
\(h^0(D,\OO_D(np))\) increases by one at every step from \(n=3\)
onwards. For \(n\) large this dimension is \(n+1-\pa(D)\),
so \(\pa(D)\le2\). This counts the arithmetic genus even if \(D\)
has singularities away from \(p\). Now \(M\cdot D=m\ge5\), and
\eqref{curve} contradicts the failure on \(D\). This proves
Theorem~\ref{main} for \(L^3\ge2\).

\papersection{The bicanonical pencil and the canonical ring}\label{ringsect}

When \(L^3=1\) our surface section has \(K_S^2=1\).
We shall need the following result about its canonical ring.
As usual \(p_g(S)=h^0(S,K_S)\) and \(q(S)=h^1(S,\OO_S)\).

\begin{theorem}\label{ring}
Let \(S\) be a connected Gorenstein stable surface with \(K_S^2=1\)
and \(q(S)=0\). Then its canonical ring is generated in degrees
at most five. If \(p_g(S)=0\), the bicanonical system is a pencil
without fixed components and its base scheme has length four.
\end{theorem}

For \(p_g>0\) the canonical rings have been determined by
Franciosi, Pardini and Rollenske \cite[Theorem~3.3]{FPRcan}.
The generator degrees are \(1,1,2,5\) for \(p_g=2\) and
\(1,2,2,3,3\) for \(p_g=1\). These exhaust the positive geometric
genera. We are left with the Gorenstein stable numerical Godeaux
surfaces. For canonical models of smooth numerical Godeaux surfaces
see Stenger \cite[Corollary~3.1.2 and Proposition~3.2.4]{Stenger}
for both assertions, and for explicit canonical rings of stable
Godeaux surfaces see Franciosi and Rollenske \cite{FR}.

Assume henceforth \(p_g=0\). Put \(K=K_S\) and
\(R_j=H^0(S,jK)\). As \(K^2=1\), the surface is integral.
By \eqref{strata}, duality and \(q=0\),
\begin{equation}\label{reg}
 H^1(S,jK)=0\quad(j\in\mathbb Z),\qquad
 \dim R_j=1+\frac{j(j-1)}2\quad(j\ge2),
\end{equation}
where the second equality follows from Riemann--Roch
\cite[Theorem~3.1 and Corollary~3.2]{LR16}. In particular
\(|2K|\) is a pencil.

\subsection*{A fixed component}
Suppose an integral curve \(F\) is fixed. Take a member \(C=(\sigma=0)\)
through a point outside the base locus. Since \(K\cdot C=2\),
its cycle consists of \(F\) and one other integral curve \(M\),
each of \(K\)-degree one. The curve \(C\) is reduced by purity
and connected by \eqref{reg}. A member missing the chosen point
cuts out on \(M\) a divisor of degree two containing \(F\cap M\).
Consequently \(1\le\ell(F\cap M)\le2\). But \(\omega_C=3K|_C\),
so \eqref{intersection} gives
\[
             \ell(F\cap M)=5-2\pa(F)=5-2\pa(M).
\]
Thus both components have arithmetic genus two and their intersection
is a single reduced point \(p\).

We check that \(p\) is smooth on both components. The duality
calculation giving \eqref{intersection} identifies the maximal
ideal \(\mm\) of either local curve ring \(A\) at \(p\) with a
canonical module. In particular \(\End_A(\mm)=A\). If \(\mm\)
were not principal, every fraction taking \(\mm\) into \(A\)
would take it into \(\mm\), since a unit in the image would make
\(\mm\) principal. This would give
\((A:\mm)=\End_A(\mm)=A\), whereas the residue sequence gives
\[
                 (A:\mm)/A\simeq\Ext^1_A(\CC,A)\ne0
\]
by depth one. Thus the two branches are smooth, and since their
intersection has length one they form a separating node of \(C\).

Since \(F\) is fixed, all sections in \(R_2\) vanish along it.
We claim that some nonzero section vanishes to order at least two
at the generic point of \(F\).
It suffices to show that at the generic point of \(F\)
the first-order terms of the sections in the pencil are all
constant multiples of that of \(\sigma\).
Put \(I=\II_{F,S}\) and \(J=\II_{F,C}\). Consider the conormal
sequence
\begin{equation}\label{conormal}
       0\longrightarrow\OO_F(-C)\xrightarrow{\ \sigma\ } I/I^2
                 \longrightarrow J/J^2\longrightarrow0.
\end{equation}
At the generic point of \(F\) the quotient by \(\sigma\) has
length one. Thus \(S\) is regular there and \(\sigma\) is a uniformizer.
The first map is generically injective, hence injective since its
source is invertible on \(F\). On the other hand restriction to
\(M\) identifies \(J\) with \(\II_{p,M}\), and
\(J^2\) with its square, so \(J/J^2\) has length one at \(p\).

Let \(A_F\) be \((I/I^2)(2K)\) modulo torsion. By \eqref{conormal}
the section \(\sigma\) embeds \(\OO_F\) in \(A_F\) with cokernel of
length at most one at \(p\). Since \(p\) is smooth on \(F\),
\(A_F\) is either \(\OO_F\) or \(\OO_F(p)\). Both have only one
independent section. Indeed, a nonconstant function with at most a
simple pole at \(p\) and regular elsewhere would give a finite map
of degree one to \(\PP^1\), hence an isomorphism.

It follows that the map \(R_2\to H^0(F,A_F)\) has a nonzero
kernel. Take a nonzero \(g\) in it.
At the generic point of \(F\), the section \(g\) has order at
least two, so its entire cycle of zeros is \(2[F]\).
This gives a third section
\[
                          \sigma^2/g\in H^0(S,2K).
\]
Indeed, the quotient is regular at the generic point of \(F\),
and at every other codimension-one point \(g\) is a unit. It
extends over \(S\) by Serre's condition \(S_2\). Since \(\sigma/g\)
is nonconstant, \(g,\sigma,\sigma^2/g\) are linearly independent, contrary
to \(\dim R_2=2\).

\subsection*{The base scheme}
Take a basis \(a,b\) of \(R_2\). Since there is no fixed curve,
\(a,b\) cut out a complete intersection \(U\) of length
\((2K)^2=4\). For each \(j\) write
\(\rho_j:R_j\to H^0(U,jK|_U)\) for restriction. The Koszul
sequence, together with \eqref{reg}, gives
\begin{equation}\label{koszul}
  0\longrightarrow R_{j-4}\longrightarrow R_{j-2}^{\oplus2}
      \xrightarrow{\ (a,b)\ } \ker\rho_j\longrightarrow0.
\end{equation}
In degree three the kernel is zero and \(\dim R_3=4\).
In degree four the kernel has dimension three and \(\dim R_4=7\).
Thus \(\rho_3\) and \(\rho_4\) are both onto.

Every integer \(j\ge6\) is a sum of threes and fours. Products of
sections of these degrees therefore fill \(H^0(U,jK|_U)\).
Indeed, every line bundle on the finite scheme \(U\) is trivial,
so we can choose all factors but one to restrict to generators and
let the last factor vary. This uses the full scheme \(U\), even
if it is supported at a single point. Subtracting a sum of such
products from a given section of \(jK\) leaves an element of
\(aR_{j-2}+bR_{j-2}\) by \eqref{koszul}. Induction on \(j\)
proves Theorem~\ref{ring}.\hfill\(\square\)

\papersection{Volume one}\label{small}

Return to the threefold \(X\) and its section \(S=(s=0)\),
and suppose \(L^3=1\). By Proposition~\ref{section},
\[
                      K_S^2=1,\qquad \chi(\OO_S)>0 .
\]
Franciosi, Pardini and Rollenske \cite[Proposition~4.2]{FPRirr}
show that a Gorenstein stable surface of volume one is irregular
if and only if its Euler characteristic is zero. Hence~\(q(S)=0\).
The vanishing of \(H^1(X,-L)\) and \(H^2(X,-L)\) gives
\(H^1(X,\OO_X)=0\) as well. Since \(\chi(\OO_X)=0\), we have
\[
                        h^0(X,K_X)=1+h^2(X,\OO_X).
\]
Since \(K_X\cdot L^2=0\), a nonzero canonical section has no zeros.
Consequently \(K_X\sim0\) and \(H^2(X,\OO_X)=0\).

Together with Kodaira vanishing and duality this proves
\[
                   H^i(X,tL)=0\qquad (i=1,2,\ t\in\mathbb Z).
\]
For \(K_X\sim0\) and \(L^3=1\) this vanishing was already given
by Fujita \cite[Theorem~A(1) and Proposition~C]{Fujita86} in his
study of polarized manifolds of sectional genus two.

\enlargethispage*{\baselineskip}
We now have \(K_S=L|_S\) as line bundles. In every degree \(j\ge0\)
the sequence
\[
  0\longrightarrow H^0(X,(j-1)L)\xrightarrow{\ s\ }H^0(X,jL)
          \longrightarrow H^0(S,jK_S)\longrightarrow0
\]
is exact. In particular \(p_g(S)=h^0(X,L)-1\), and we have
\[
                R(X,L)/(s)\simeq R(S,K_S),
       \qquad R(X,L)=\bigoplus_{j\ge0}H^0(X,jL).
\]
By Theorem~\ref{ring} we may choose homogeneous generators of
\(R(S,K_S)\) in degrees at most five. Lift them to \(X\) and
adjoin \(s\). They generate \(R(X,L)\), since after
subtracting a polynomial in the lifts we can divide by \(s\) and
argue by induction on the degree.

The complement of the ample divisor \(S\) is affine. Every regular
function there has poles bounded by \(jS\) for some \(j\), so
it is of the form \(\sigma/s^j\) with \(\sigma\in H^0(X,jL)\).
Consequently the coordinate ring of \(X\setminus S\) is generated
by the quotients \(g/s^i\), where \(g\) runs through our homogeneous
generators and \(i=\deg g\). Since \(i\le5\), for every \(m\ge5\)
we can write
\[
                         \frac{g}{s^i}=\frac{gs^{m-i}}{s^m}.
\]
Thus in the trivialization given by \(s^m\) the sections of \(mL\)
generate the coordinate ring as an algebra. On a closed subscheme
of length two they generate its quotient algebra, either
\(\CC\oplus\CC\) or \(\CC[\epsilon]/(\epsilon^2)\). In both
algebras \(1\) and any nonconstant element form a basis. Since
\(s^m\) supplies \(1\), the restriction map is surjective.
The reduction of \S\ref{reduction} completes the proof
of Theorem~\ref{main}.\hfill\(\square\)

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}

\end{document}